\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Pbb}{\mathcal P}
\newcommand{\Lop}{\mathcal L}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\cl}{\overline{\operatorname{co}}}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\title[Positive eigenlaws and multiscale energy]{Positive Eigenlaws and Multiscale Energy Inequalities\break for the Initialized Kolakoski Sequence}
\author{Chunqing Liu}
\author{Chuyu Liu}
\begin{document}
\begin{abstract}
Let $B$ be the prefix-sum map of the classical initialized Kolakoski word.
We characterize the positive eigenvalues of the marked run-expansion count operator on the closed convex tail hull of the actual prefix empirical laws. They form precisely the scalar long-window growth interval of the canonical orbit $B^h(2)$, and every value is realized by positive weighted averages along that one orbit. On each such eigenlaw, all literal descendant-width moments and their highest-phase correlations satisfy exact identities. The uniform smooth-word frequency bound then forces any noncentral eigenvalue $c$ to carry a persistent width-weighted conditional squared bias of at least $[12500(c-3/2)]^2$.
Independently, alternating ranks of ancestor cells of length label two give a Bessel inequality with explicit constant $9917/630<16$ on every complete ancestor cut, with a quantitative extension to ordinary prefixes and growing heights. These two energy estimates act on different observables. Neither asserts convergence of the letter frequencies.
\end{abstract}
\maketitle

\section{Introduction}

The Kolakoski word is the infinite sequence $K=122112122\cdots$ over
$\{1,2\}$ that equals its sequence of run lengths. The problem of whether its
two letter frequencies converge to $1/2$ remains a motivating question in
combinatorics on words and dynamics
\cite{Oldenburger,Kolakoski,DekkingStructure,DellaCorte}. We work with this
particular initialization throughout.

A stationary measure on a space of smooth words need not be a limit of
prefix laws of $K$. Likewise an eigenlaw on an abstract space of phase
sequences need not describe any part of the initialized word. This
distinction leads to a precise realizability question: for which positive
numbers $c$ does the expansion count operator admit a probability
eigenmeasure lying in the closed convex tail hull of those \emph{actual}
prefix laws? The abstract smooth-word measure approach and the history of
phase parities are classical starting points
\cite{DekkingLong,DellaCorte}. The marked child rule used below is also
explicit in Paglino's work on biased fixed laws \cite{PaglinoFixed}.
We do not introduce that rule or assume a symmetric reference law.
The canonical nested rows and their alternative ray expansions are discussed
extensively in \cite{PaglinoRay}; constraints on actual prefix and
row-average limit laws appear in \cite{PaglinoLimit}. In our earlier work
\cite{LiuLiu}, actual-prefix invariant laws are used for discrepancy and
interval moments. None of these constructions is taken as a premise
that a specified positive count-eigenlaw belongs to the initialized convex tail.

The two-scale joint cut-optimum theorem \cite[Theorems 5.1 and 6.1]{LiuLiuCut}
constructs complete infinite matchings in two signed inventories of the
same word. It is complementary to our multi-height tests, but is not
used in their proofs.

Our first result identifies the desired set as a closed interval, with a
description involving only the scalar growth of one canonical prefix
orbit. The scalar endpoints are the classical lower and upper Bohl growth
rates, in multiplicative notation; compare the scalar dichotomy spectrum
and weighted shifts in \cite{Potzsche}. The point here is their realization
by positive measures on a specific empirical tail hull, rather than the
classical scalar interval construction itself. In particular, the result
does not assert that such an eigenmeasure is an individual subsequential
limit of prefixes. The proof works without a priori existence of any
letter-frequency limit.

The interval provides a quantitative constraint on every possible
noncentral eigenlaw. The same eigenlaw must carry a persistent highest-phase
correlation, with an explicit lower bound for a certain conditional
energy. The relevant entropy here is binary conditional entropy under
descendant-width tilts. It is not the entropy of a succession of labels
along an inverse ancestor path, studied in \cite{PaglinoAncestor}, nor
information about the ergodic component of a symmetric model measure,
studied in \cite{PaglinoInformation}. Length weighting of addresses is a
standard induced-system mechanism, also used in \cite{PaglinoAddress}.
In particular the length-weighted random-ray estimates of \cite[Section 1.4,
Theorem 6]{PaglinoRay} do not presume that the initialized ray is typical.

A second, independent result works on finite pieces of the actual word:
we construct normalized reciprocal-width vectors whose Gram entries decay
with the difference of ancestor heights. They have an explicit uniform
Bessel bound, independent of position, depth and the real observable being
tested. Its proof is just cancellation along the ordered selected cells
together with a productive-cell width bound and the elementary Schur
estimate. A truncation argument transfers this estimate to nonaligned
prefixes, allowing a height that increases with the prefix length. Paglino \cite{PaglinoOneMean} studies an important but different square-summability
condition on the maximum bias contrast of two expanded halves of $22$.
Our tests instead combine all selected descendants in their true order
and use reciprocal widths; they allow an arbitrary physical observable. The
Bessel upper bound is not an upper bound for the conditional energy in the
first result. This distinction matters in relation to the open
frequency problem.

\section{The marked expansion of the actual word}\label{sec:marked}

We use zero-based indexing and write
\[
 B(n)=\sum_{i=0}^{n-1}K_i\quad(n\geq0),
 \qquad D(n)=2B(n)-3n .
\]
The run identity is
\begin{equation}\label{eq:run}
 K[B(i),B(i+1))=(1+(i\bmod2))^{K_i},
\end{equation}
where for integers $s<t$ the notation $K[s,t)$ means the
corresponding word, and the exponent on a letter means repetition.
In particular, $B$ is strictly increasing, $B(0)=0$ and $B(1)=1$.
It maps the nonnegative integers to themselves and $B(n)>n$ for $n\geq2$.
Throughout, $B^h$ means iteration, not a numerical power. No factor of
$K$ contains $111$ or $222$.

For a compact marked space it is convenient to use a two-sided collar.
Extend $K$ by $K_{-i}=K_i$, and $B$ to negative integers by
$B(i)=-\sum_{i\leq j<0}K_j$.
Then $B(1-i)=1-B(i)$ for all $i\in\Z$. Reflection of the interval
in \eqref{eq:run} about the site zero gives the same run identity on
all of $\Z$. Thus this collar also is smooth; the positive word has
not been changed. Let $T$ be the left shift on two-sided words, put
\[
 p(i)=(B^j(i)\bmod 2)_{j\geq0},\qquad
 y_i=(T^i K,p(i)),
\]
and take the compact spaces
\[
 Z=\overline{\{y_i:i\geq1\}},\qquad
 Z_\infty=\bigcap_{m\geq1}\overline{\{y_i:i\geq m\}}
\]
in the product topology on
$\{1,2\}^{\Z}\times\{0,1\}^{\N_0}$, where $\N_0=\{0,1,2,\ldots\}$.
Only this actual closure, not the whole product space or the full
smooth-word hull, will be used for our laws.

For $d\in\{1,2\}$ define the phase homeomorphism $U_d$ by
\begin{equation}\label{eq:phase}
 U_d(b,t)=(1-b,U_{1+b}^{\,d}(t)),
\end{equation}
where $b$ is the first bit and $t$ the remaining ray. This formula is
defined inductively on finite truncations: on the empty ray the map is
the identity. Each finite map is bijective since the first bit flips
and the map on each shorter tail is a permutation. Prefix compatibility
gives the homeomorphism on the infinite product. By \eqref{eq:run},
$p(i+1)=U_{K_i}p(i)$. Indeed the first bit flips, and the new lower-row
cut is reached by moving through $K_i$ consecutive copies of the letter
$1+(i\bmod2)$; induction on the number of bits proves the assertion.
The continuous map
\[
 S(x,p)=(Tx,U_{x_0}p)
\]
therefore sends $y_i$ to $y_{i+1}$ and maps $Z$ into $Z$.

Given a two-sided word $x$ and a bit $b$, let $E_b x$ be the two-sided
run expansion whose run indexed $j$ consists of $x_j$ copies of
$1+((b+j)\bmod2)$, with run zero starting at site zero. The map $E_b$
is continuous, as both lengths and their reciprocals are bounded.
For $y=(x,p)\in Z$ and $0\leq u<x_0$ define
\[
 \Phi(y,u)=
 \big(T^u E_{p_0}x,\ U_{1+p_0}^{\,u}(p_1,p_2,\ldots)\big).
\]
Both the allowed offsets and this map are continuous on their
(clopen) domains. The run identity and \eqref{eq:phase} give
\begin{equation}\label{eq:physical}
 \Phi(y_i,u)=y_{B(i)+u}\qquad(0\leq u<K_i).
\end{equation}
By closure, the children of every state in $Z$ belong to $Z$.

Define the positive expansion count operator on finite Borel measures by
\[
 \Lop\delta_y=\sum_{0\leq u<x_0}\delta_{\Phi(y,u)}.
\]
In other words, its dual on continuous functions is
$(\Lop^* f)(y)=\sum_{u<x_0} f(\Phi(y,u))$. Thus it is weakly
continuous, and its norm on signed measures in total variation is at most
two (we use the total mass of the variation). Its action counts children
with multiplicity, even if labels coincide.

\subsection{Actual prefix laws}

The canonical orbit starts at cut two. Define
\[
 n_k=B^k(2),\quad L_k=n_k-1,\quad
 \mu_n=\frac1{n-1}\sum_{1\leq i<n}\delta_{y_i}\ (n\geq2),
 \quad \nu_k=\mu_{n_k}.
\]
Since $n_k$ is strictly increasing, it tends to infinity.
From \eqref{eq:physical}, $B(1)=1$ and exact concatenation of the
run intervals, for all $H\geq0$ we have
\begin{equation}\label{eq:orbit}
 \Lop^H\delta_{y_1}=\sum_{1\leq i<n_H}\delta_{y_i},
 \qquad
 \Lop^H\mu_n=\frac{B^H(n)-1}{n-1}\mu_{B^H(n)},
 \qquad
 \Lop\nu_k=\frac{L_{k+1}}{L_k}\nu_{k+1}.
\end{equation}
The missing initial site zero causes no asymptotic error, but its
omission makes these count identities exact.

Let $\Pbb(Z)$ denote probability measures equipped with weak convergence.
Define the two convex tail sets by
\begin{equation}\label{eq:tail}
 \Kcal_{\mathrm{all}}=\bigcap_{N\geq2}\cl\{\mu_n:n\geq N\},
 \qquad
 \Kcal_{\mathrm{can}}=\bigcap_{m\geq0}\cl\{\nu_k:k\geq m\}.
\end{equation}
Both are nonempty compact convex subsets of $\Pbb(Z)$, and
$\Kcal_{\mathrm{can}}\subseteq\Kcal_{\mathrm{all}}$.
Every law in either set is $S$-invariant. For any continuous $f$,
its integral of $f\circ S-f$ over $\mu_n$ is at most
$2\|f\|_\infty/(n-1)$ in absolute value, by telescoping. This passes
to the convex tails. Also each law gives full mass to $Z_\infty$:
for every $m$, the closed tail $\overline{\{y_i:i\geq m\}}$
has $\mu_n$-mass at least $1-(m-1)/(n-1)$. The inequality passes
to convex combinations and weak limits (by the closed-set
inequality), then to the countable intersection. We make no
ergodicity claim.

\section{The positive eigenvalue interval}\label{sec:eigen}

For integers $H\geq1$ put
\[
 a_H=\liminf_{k\to\infty}\log\frac{L_{k+H}}{L_k},\qquad
 b_H=\limsup_{k\to\infty}\log\frac{L_{k+H}}{L_k}.
\]
All logarithms unless otherwise specified are natural. Since
$1\leq L_{k+1}/L_k\leq2$, exact multiplication of consecutive
ratios yields
$a_{H+J}\geq a_H+a_J$ and $b_{H+J}\leq b_H+b_J$.
The superadditive and subadditive limit lemma gives
\begin{equation}\label{eq:rates}
 \gamma_- = \lim_{H\to\infty}\frac{a_H}{H}
             =\sup_{H\geq1}\frac{a_H}{H},\qquad
 \gamma_+ = \lim_{H\to\infty}\frac{b_H}{H}
             =\inf_{H\geq1}\frac{b_H}{H},
 \qquad c_\pm=e^{\gamma_\pm}.
\end{equation}
For example, splitting a long integer length into multiples of a fixed
length and a bounded remainder proves the superadditive formula;
the other is dual. In particular $c_-\leq c_+$.
These are long-window growth rates for the positive scalar recursion
$L_{k+1}=(L_{k+1}/L_k)L_k$, not extrema of the one-step ratios.

We use one quantitative input from the smooth-word literature.
Cassaigne and Henry \cite[Proposition 5.1]{CassaigneHenry}, with
letter complementation, give a threshold beyond which every smooth
factor over $\{1,2\}$ has numerical mean in
\begin{equation}\label{eq:CH}
 [\alpha,\beta],\qquad
 \alpha=\frac{18749}{12500},\qquad \beta=\frac{18751}{12500}.
\end{equation}
Here we only need the non-strict inequalities, and the threshold is
independent of the factor and its position. Their proposition records
the earlier frequency estimates of Rao and Nilsson \cite{Rao,Nilsson}.
In particular it applies to each sufficiently long factor of $K$;
it is stronger than an ordinary-prefix-only bound.
As $L_{k+1}/L_k$ is the mean of the actual factor $K[1,n_k)$,
\begin{equation}\label{eq:band}
 \alpha\leq c_-\leq c_+\leq \beta.
\end{equation}

\begin{theorem}[Realization on actual convex tails]\label{thm:eigen}
The set of positive real $c$ for which there exists
$\mu\in\Kcal_{\mathrm{all}}$ satisfying $\Lop\mu=c\mu$ is
exactly $[c_-,c_+]$. Every value is attained already in
$\Kcal_{\mathrm{can}}$, by an eigenlaw which is a weak limit of
normalized positive weighted sums of the actual canonical prefix
laws, with all their indices tending to infinity. Each such law is
spatially stationary and supported on $Z_\infty$.
\end{theorem}

\begin{proof}
We prove the restriction first and then construct the laws.

\emph{Necessity.}
If $n_k\leq n<n_{k+1}$, strict monotonicity of $B$ gives, for
every fixed $H$,
\begin{equation}\label{eq:bracket}
 \frac{L_{k+H}}{L_{k+1}}
 \leq\frac{B^H(n)-1}{n-1}
 \leq\frac{L_{k+H+1}}{L_k}.
\end{equation}
Both bounding ratios differ from the canonical ratio
$L_{k+H}/L_k$ by multiplicative factors between $1/2$ and two.
The descendant count function $A_H=(\Lop^*)^H\one$ is continuous.
Its integral against $\mu_n$ is the middle ratio in
\eqref{eq:bracket}, by \eqref{eq:orbit}. An eigenprobability has
$\int A_H\,d\mu=c^H$. If $\mu\in\Kcal_{\mathrm{all}}$ this
integral lies between the asymptotic lower and upper bounds for the
actual ratios, since it depends linearly and continuously on a law.
Applying \eqref{eq:bracket} and taking logarithms gives
\[
 a_H-\log2\leq H\log c\leq b_H+\log2.
\]
Division by $H$ and \eqref{eq:rates} show $c\in[c_-,c_+]$.
This comparison is the reason the set of all prefix cutoffs yields
no additional eigenvalue.

\emph{Interior realization.}
Assume $c_-<c_+$ and choose $c$ strictly between them.
Choose $\epsilon>0$ so that
$\gamma_-<\log c-2\epsilon$ and $\gamma_+>\log c+2\epsilon$.
For arbitrarily large $H$, there are arbitrarily late $p$ for which
$\log(L_{p+H}/L_p)\geq H(\log c+\epsilon)$.
For that same $H$, choose $q\geq p+H$ arbitrarily late with
$\log(L_{q+H}/L_q)\leq H(\log c-\epsilon)$.
The existence of both windows follows directly from
\eqref{eq:rates} and the definitions of the limsup and liminf,
with $H$ fixed while choosing $p,q$. The windows need not be
nearby; they lie on the same actual orbit.

Put $w_j=L_jc^{-j}$ and
\[
 Z_H=\sum_{j=p}^{q+H-1}w_j,qquad
 \rho_H=Z_H^{-1}\sum_{j=p}^{q+H-1}w_j\nu_j .
\]
The weight relation $w_jL_{j+1}/L_j=cw_{j+1}$ gives arithmetic
cancellation of all internal terms:
\begin{equation}\label{eq:telescope}
 \Lop\rho_H-c\rho_H
 =\frac c{Z_H}(w_{q+H}\nu_{q+H}-w_p\nu_p).
\end{equation}
The high window supplies an internal weight
$w_{p+H}\geq e^{\epsilon H}w_p$ and the low window supplies
$w_q\geq e^{\epsilon H}w_{q+H}$. Consequently
$\|\Lop\rho_H-c\rho_H\|_{\TV}\leq 2c e^{-\epsilon H}$.
Taking $H\to\infty$, with $p\to\infty$, a weak cluster law lies
in $\Kcal_{\mathrm{can}}$ and is a $c$-eigenlaw.
If the interval is nondegenerate its endpoints follow by compactness,
approaching each endpoint from inside. A diagonal selection of the
approximating sums makes the contributing indices tend to infinity,
also at the endpoints.

\emph{The singleton case.}
If $c_-=c_+=c$, unrestricted averaging need not cancel the endpoints.
We use a tapered sum without assuming divergence of a critical
resolvent. Given $\epsilon>0$, fix $H_0$ so that both
$a_{H_0}/H_0$ and $b_{H_0}/H_0$ differ from $\log c$ by
less than $\epsilon/2$.
For all $k\geq K_0$, with $K_0$ chosen sufficiently large,
the length-$H_0$ window has logarithmic rate within $\epsilon$
of $\log c$. Consecutive $H_0$-blocks and one bounded
remainder therefore give a finite $C_\epsilon$, independent of
$k,j\geq K_0$, such that
\[
 \left|\log\frac{w_j}{w_k}\right|
 \leq\epsilon|j-k|+C_\epsilon .
\]
For $m\geq K_0$ define
\[
 A_j=w_j e^{-2\epsilon|j-m|}\ (j\geq K_0),\qquad
 Z_m=\sum_{j\geq K_0}A_j,\qquad
 \rho_m=Z_m^{-1}\sum_{j\geq K_0}A_j\nu_j .
\]
The series converges in total variation, since
$A_j/w_m\leq e^{C_\epsilon-\epsilon|j-m|}$.
It is a convex sum with $Z_m\geq w_m$.
When \eqref{eq:orbit} shifts the sum one index forward,
successive taper factors have ratio between
$e^{-2\epsilon}$ and $e^{2\epsilon}$. The initial endpoint is
the only missing term. Thus
\[
 \|\Lop\rho_m-c\rho_m\|_{\TV}
 \leq c(e^{2\epsilon}-1)+c\,A_{K_0}/Z_m
 \leq c(e^{2\epsilon}-1)+c e^{C_\epsilon-\epsilon(m-K_0)} .
\]
Let $\epsilon$ tend to zero, $K_0$ tend to infinity, and for
each choice pick $m$ sufficiently large. Compactness and weak
continuity give a $c$-eigenprobability in
$\Kcal_{\mathrm{can}}$. The stationarity and support properties
were proved after \eqref{eq:tail}.
\end{proof}

\begin{remark}
The positive-law conclusion in Theorem~\ref{thm:eigen} concerns
only the sets in \eqref{eq:tail}. It is not a computation of the
operator spectrum on all signed measures on $Z$, nor does it assert
that a probability sampled at a single prefix length is asymptotically
an eigenlaw. In particular the proof does not select an independently
phased expansion or an abstract fixed law.
\end{remark}

\section{Consequences for one fixed eigenlaw}\label{sec:bias}

For $y=(x,p)\in Z$ write $V_h(y)$ for the ordered word of
digits of all children at depth $h$ of its source site, and
$\ell_h=|V_h|$ for its length. Thus $V_0=x_0$,
$\ell_0=1$, $\ell_1=x_0$, and $\ell_h=A_h$ from the preceding
proof. Define the signed alternating numerical sum
\[
 R_h=\sum_{j=0}^{\ell_h-1}(-1)^j(V_h)_j,
 \qquad q_h=2p_h-1 .
\]
By the actual transport rule, $V_{h+1}$ is the alternating run
expansion of $V_h$ starting with letter $1+p_h$.
This holds on $Z$ because the word in question uses only finitely
many bits and is the corresponding true word on approximating
points. In particular
\begin{equation}\label{eq:width}
 \ell_{h+2}=\tfrac32\ell_{h+1}+\tfrac12q_h R_h.
\end{equation}
Indeed the difference between the numbers of twos and ones in
$V_{h+1}$ is $q_hR_h$, and the sum of its numerical digits is
$\ell_{h+2}$. The word $V_h$ needs only $x_0,p_0,\ldots,p_{h-1}$,
and $\ell_{h+1}$ is the sum of digits of $V_h$.

\begin{theorem}[Persistent weighted conditional energy]\label{thm:bias}
Let $\mu\in\Kcal_{\mathrm{all}}$ be a probability with
$\Lop\mu=c\mu$. For every $h\geq0$,
\begin{equation}\label{eq:moments}
 \int\ell_h\,d\mu=c^h,\qquad
 \int q_hR_h\,d\mu=2(c-\tfrac32)c^{h+1}.
\end{equation}
Set $\mathcal F_h=\sigma(x_0,p_0,\ldots,p_{h-1})$,
$\theta_h=\E_\mu[q_h\mid\mathcal F_h]$, and
$\displaystyle d\lambda_h=\frac{\ell_{h+1}}{c^{h+1}}\,d\mu$.
These are probability tilts of the same law $\mu$. Then
\begin{align}
 \liminf_{h\to\infty}\int\theta_h^2\,d\lambda_h
 &\geq [12500(c-\tfrac32)]^2,\label{eq:energy}\\
 \liminf_{h\to\infty}\int
 \left\{\log2-H_{\mathrm{bin}}\big(\tfrac{1+\theta_h}{2}\big)\right\}
 d\lambda_h
 &\geq \tfrac12[12500(c-\tfrac32)]^2,\label{eq:entropy}
\end{align}
where $H_{\mathrm{bin}}(t)=-t\log t-(1-t)\log(1-t)$ with
the continuous convention at $0,1$.
\end{theorem}
\begin{proof}
Since $\Lop^h\mu=c^h\mu$, the total masses give the first
identity in \eqref{eq:moments}. Integration of \eqref{eq:width}
gives the second, for every height simultaneously on the same law.

Both $R_h$ and $\ell_{h+1}$ are $\mathcal F_h$-measurable.
Thus $\lambda_h$ is normalized and the conditional expectation
of $q_h$ given $\mathcal F_h$ under $\lambda_h$ is again $\theta_h$.
It follows that
\begin{equation}\label{eq:weighted}
 2(c-\tfrac32)
 =\int\frac{R_h}{\ell_{h+1}}\theta_h\,d\lambda_h .
\end{equation}
To bound the ratio, use \eqref{eq:CH} on the actual
expanded factor $V_{h+1}$, not on an arbitrary alternating sum.
By the identity preceding \eqref{eq:width}, for some fixed
threshold $M_0$,
\[
 |R_h|/\ell_{h+1}\leq 1/6250
 \quad\text{if }\ell_{h+1}\geq M_0,
 \qquad |R_h|/\ell_{h+1}\leq1\quad\text{always}.
\]
Every such finite word on $Z$ occurs in $K$ because it is
determined by finitely many coordinates.
There is no uniform lower-width assumption on single source sites.
Instead, the exceptional short words have
$\lambda_h(\ell_{h+1}<M_0)\leq M_0/c^{h+1}$.
As $c\geq\alpha>1$, this tends to zero. Substituting into
\eqref{eq:weighted} and using $|\theta_h|\leq1$ gives
\[
 2|c-\tfrac32|
 \leq\frac1{6250}\int|\theta_h|\,d\lambda_h
            +\frac{M_0}{c^{h+1}} .
\]
Cauchy--Schwarz under the probability $\lambda_h$ proves
\eqref{eq:energy}.
Finally as a function of $t\in(-1,1)$ the quantity
$\log2-H_{\mathrm{bin}}((1+t)/2)$ has value and derivative
zero at zero and second derivative $1/(1-t^2)\geq1$.
It is therefore at least $t^2/2$, with continuous extension
to the endpoints. This proves \eqref{eq:entropy}.
\end{proof}

\begin{corollary}
If the actual weighted energy in \eqref{eq:energy} has lower
limit zero on every eigenlaw in $\Kcal_{\mathrm{can}}$, then
$c_-=c_+=3/2$.
If the ordinary limit $D(n)/n=m$ exists, the interval is the
singleton $\{(3+m)/2\}$. In particular, a nondegenerate interval
would rule out existence of the ordinary frequency limit.
\end{corollary}
\begin{proof}
The first assertion follows from Theorems~\ref{thm:eigen}
and \ref{thm:bias}. For the second, $B(n)/n\to(3+m)/2$;
hence $L_{k+1}/L_k=(B(n_k)-1)/(n_k-1)$ tends to that value.
For fixed $H$, the $H$-step ratios are products of $H$
consecutive factors tending to the same value. Then
\eqref{eq:rates} applies.
\end{proof}

The converse is not a consequence of these scalar rate bounds.
For example, an abstract positive recursion with alternating
one-step factors $r,s$, with $rs=(3/2)^2$ and $r\ne s$, has
both limiting long-window rates equal to $3/2$, despite having
nonconvergent one-step ratios. This is only a scalar illustration,
not a different initialized Kolakoski word or a counterexample to the
frequency conjecture. In particular neither Theorem~\ref{thm:eigen}
nor the conditional obstruction \eqref{eq:energy} establishes
the energy-vanishing hypothesis in the corollary.

\section{Rank-alternating ancestor vectors}\label{sec:bessel}

We now work directly on finite intervals of the actual nonnegative
word. For $h,j\geq0$ let
\[
 I_h(j)=[B^h(j),B^h(j+1))\cap\Z,\quad
 W_h(j)=|I_h(j)|,\quad g(j)=(-1)^{B(j)-j}.
\]
The word length $W_h(j)$ is the number of actual descendants of site
$j$ at height $h$. In particular $1\leq W_h(j)\leq2^h$.
Since $B(j)-j$ counts the twos strictly before $j$, the signs
$g(j)$ alternate on the increasing list of indices carrying
letter two. The exact partition property of the iterates of $B$
says that a height-$k$ cell is the ordered disjoint union of
height-$h$ cells with indices
$B^{k-h}(j)\leq i<B^{k-h}(j+1)$, for $h\leq k$.

Fix $H\geq0$, integers $0\leq u<v$, and the complete cut
$J=[B^H(u),B^H(v))\cap\Z$, of length $n>0$. At height $h\leq H$
take the selected index set
\[
 \mathcal A_h(J)=
 \{j:B^{H-h}(u)\leq j<B^{H-h}(v),\ K_j=2\}.
\]
For $i\in J$ define $U_h(i)=g(j)/W_h(j)$ on any selected
cell $I_h(j)$, and zero on the other cells.
The normalization and test against a real observable $f$ are
\[
 S_h(J)=\sum_{j\in\mathcal A_h(J)}\frac1{W_h(j)},\qquad
 T_h(J;f)=\sum_{j\in\mathcal A_h(J)}
     \frac{g(j)}{W_h(j)}\sum_{i\in I_h(j)} f(i).
\]
Thus $S_h=\|U_h\|_2^2$, $T_h=\langle f,U_h\rangle$ for
counting measure on $J$. Put
$Q_h(J;f)=T_h(J;f)/\sqrt{nS_h(J)}$ if $S_h(J)>0$ and zero
otherwise.

\begin{theorem}[Complete-cut Bessel inequality]\label{thm:bessel}
For all such cuts $J$, heights $H$ and observables $f:J\to\R$,
\begin{equation}\label{eq:bessel}
 \sum_{h=0}^H |Q_h(J;f)|^2
 \leq C_*\,\frac1n\sum_{i\in J}|f(i)|^2,
 \qquad C_*=\frac{9917}{630}<16.
\end{equation}
The constant is uniform over the position and height of the cut.
\end{theorem}

\begin{proof}
For $h<k$, a selected height-$k$ cell contains a consecutive
list of height-$h$ cells. Since the integral of $U_h$ over
a selected cell equals its rank sign, the integral over the
containing cell has absolute value at most one; selected child
signs alternate irrespective of how the two heights are correlated.
Multiplying by the constant $U_k$ within each of its selected cells
gives
\begin{equation}\label{eq:cancellation}
 |\langle U_h,U_k\rangle|\leq S_k(J).
\end{equation}

The other ingredient is uniform productivity of the selected letter
two. The first descendant word of a two has length two; the second
has length at least two. If the second has length exactly two, the
first word was $11$, whose expansion gives $12$ or $21$.
Thus the third has length at least three. In any true factor of
length $m$, there are at least $\lfloor m/3\rfloor$ twos by the
absence of $111$. Its expanded length is at least
$m+\lfloor m/3\rfloor$. So define the lower lengths
\[
 m_1=m_2=2,\qquad m_3=3,\qquad
 m_{d+1}=m_d+\lfloor m_d/3\rfloor\quad(d\geq3).
\]
Every depth-$d$ descendant word of a two has length at least $m_d$,
and at least $r_d=\lfloor m_d/3\rfloor$ twos for $d\geq3$.

Take $d=k-h\geq3$. In each selected height-$k$ cell, at least $r_d$
of its height-$h$ children are selected. If their widths are
$l_1,\ldots,l_r$, then $r\geq r_d$ and
$\sum_s l_s\leq W_k(j)$ for that parent. Cauchy--Schwarz gives
$\sum_s l_s^{-1}\geq r^2/\sum_s l_s\geq r_d^2/W_k(j)$.
Adding over the disjoint parent cells proves
\begin{equation}\label{eq:normratio}
 S_h(J)\geq r_d^2 S_k(J)\qquad(d\geq3).
\end{equation}
No lower growth bound on arbitrary cells of letter one is needed.

For $S_h>0$ let $v_h=U_h/\sqrt{S_h}$, dropping all other
indices. Equations \eqref{eq:cancellation}, \eqref{eq:normratio}
and Cauchy--Schwarz yield
$|\langle v_h,v_k\rangle|\leq b_{|h-k|}$ for $h\ne k$, where
$b_1=b_2=1$, $b_d=1/r_d$ for $d\geq3$.
The initial lower lengths are
\[
 \begin{array}{c|rrrrrrrrrrrr}
 d&1&2&3&4&5&6&7&8&9&10&11&12\\ \hline
 m_d&2&2&3&4&5&6&8&10&13&17&22&29
 \end{array}
\]
and $m_{d+1}-2\geq\frac43(m_d-2)$ for $d\geq3$.
Consequently $r_d\geq9(4/3)^{d-12}$ for $d\geq12$.
The sum of the separation bounds satisfies
\[
 \sum_{d\geq1} b_d\leq
 5+\frac12+\frac12+\frac13+\frac14+\frac15+\frac17+\frac49
 =\frac{9287}{1260}.
\]
The last term is the full geometric tail from $d=12$.
The absolute row sums of the Gram matrix, allowing at most
two heights at each separation, are thus bounded by
$1+2(9287/1260)=C_*$.
More explicitly, for arbitrary real $a_h$, using
$2|a_ha_k|\leq a_h^2+a_k^2$ gives
\[
 \left\|\sum_h a_h v_h\right\|_2^2\leq C_*\sum_h a_h^2 .
\]
Taking $a_h=\langle f,v_h\rangle$ and applying Cauchy--Schwarz
to $\langle f,\sum_h a_hv_h\rangle$ proves
$\sum_h|\langle f,v_h\rangle|^2\leq C_*\|f\|_2^2$.
After division by $n$ this is \eqref{eq:bessel}.
\end{proof}

\section{Ordinary prefixes and growing heights}\label{sec:prefix}

For ordinary prefixes the different heights need not have a common
right endpoint. We keep all complete cells at each height and omit
only its one possible partial cell. For integers $N\geq1$ let
$k_h(N)=\max\{j:B^h(j)\leq N\}$.
Use the same $S_h(N),T_h(N;f)$ formulas, summing just
$j<k_h(N)$ of letter two, and define
$Q_h(N;f)=T_h(N;f)/\sqrt{N S_h(N)}$ with the zero convention.

Suppose we have an upper width bound
\begin{equation}\label{eq:upperwidth}
 W_d(j)\leq C r^d\quad(d,j\geq0),\qquad C\geq1,\quad r>1 .
\end{equation}
The choice $C=1,r=2$ is immediate. One may take
$r=\beta=1.50008$ from \eqref{eq:CH} for some fixed $C$:
choose a threshold $M_0\geq3$, the widths do not decrease,
and on first crossing that threshold the width is at most
$2M_0$. All subsequent expansions multiply widths by at most
$\beta$, as their source words are true factors. Widths never
crossing the threshold are bounded by $M_0$.
Thus $C=2M_0$ suffices, with no numerical claim about $M_0$.

\begin{theorem}[Ordinary-prefix bound]\label{thm:prefix}
Let $f:[0,N)\cap\Z\to\R$ and
$M=\max_{i<N}|f(i)|$. Under \eqref{eq:upperwidth}, for
$H\geq0$ and $N\geq8Cr^H$,
\begin{equation}\label{eq:prefix}
 \left(\sum_{h=0}^H |Q_h(N;f)|^2\right)^{1/2}
 \leq
 \left(\frac{C_*}{N}\sum_{i<N}|f(i)|^2\right)^{1/2}
 +\sqrt{10}\,C^2 M\frac{\sqrt{H+1}\,r^H}{N}.
\end{equation}
\end{theorem}

\begin{proof}
Let $N_H=B^H(k_H(N))$ be the largest complete
height-$H$ endpoint in the prefix. We have $0<N_H\leq N$
and $N-N_H<Cr^H$. Put $J=[0,N_H)\cap\Z$.
For each $h\leq H$, the height-$h$ cells of $J$ form an
initial segment of the complete height-$h$ cells of the prefix.
Any additional complete cell lies inside the next single
height-$H$ cell, and the number of its height-$h$ children
is at most $Cr^{H-h}$. Therefore
\begin{equation}\label{eq:extras}
 |\Delta T_h|:=|T_h(N;f)-T_h(J;f)|\leq MCr^{H-h},
 \qquad S_h(J)\leq S_h(N).
\end{equation}

Write $z=N/(Cr^h)\geq8$. The inequality
$B^h(k_h(N)+1)>N$ and the maximal cell width
$Cr^h$ imply $k_h(N)>z-1\geq z/2$.
In the first $k_h(N)$ parent sites there are at least
$\lfloor k_h(N)/3\rfloor\geq k_h(N)/5$ twos; the last
inequality holds for integers at least three.
Each reciprocal width is at least $1/(Cr^h)$, hence
\begin{equation}\label{eq:denom}
 S_h(N)\geq\frac{N}{10C^2r^{2h}}.
\end{equation}
The normalization is exact:
\[
 Q_h(N;f)=
  \left(\frac{N_H S_h(J)}{NS_h(N)}\right)^{1/2} Q_h(J;f)
  +\frac{\Delta T_h}{\sqrt{NS_h(N)}} .
\]
Here the first term is zero if its selected set is empty.
Otherwise the prefactor is at most $\sqrt{N_H/N}$.
Theorem~\ref{thm:bessel} bounds the Euclidean norm over $h$
of the first terms by
\[C_*^{1/2}\left(N^{-1}\sum_{i<N}|f(i)|^2\right)^{1/2}.\]
Equations \eqref{eq:extras} and \eqref{eq:denom} bound each
error coordinate by $\sqrt{10}C^2Mr^H/N$.
The Euclidean triangle inequality proves \eqref{eq:prefix}.
\end{proof}

\begin{corollary}
Let $f_N$ be uniformly bounded and let $H=H(N)$. If
$\sqrt{H+1}\,r^H=o(N)$, the error term in \eqref{eq:prefix} tends to zero.
If $N\to\infty$ along a subsequence on which all the fixed-height
correlations $Q_h(N;f_N)$ converge to $z_h$, then
\[
 \sum_{h\geq0} |z_h|^2\leq C_*
 \liminf_{N\to\infty}\frac1N\sum_{i<N}|f_N(i)|^2
\]
where the lower limit is along that subsequence.
\end{corollary}
\begin{proof}
The first assertion follows directly from the error term,
whose assumed decay also implies $N\geq8Cr^H$ eventually.
For the second, apply \eqref{eq:prefix} at each fixed finite
height and take limits along the given subsequence.
Finally take the supremum over the finite partial sums.
\end{proof}

\section{Scope of the two energy estimates}

The first part constrains the actual marked eigenlaws, on one
law at every depth, rather than putting an assumed measure on
the space of all phase rays. In particular, failure to prove
an upper bound that makes \eqref{eq:energy} vanish leaves open
both the existence and exclusion of noncentral eigenvalues.
Nor does a collapse of the long-window interval itself give
convergence of the one-step ratios.

The second part is a uniform statement about simultaneous
signed averages over ordered selected ancestor cells. In
particular for $f(i)=2K_i-3$, it gives a bound for
these rank-alternating tests. It is not a bound for
the ordinary average of $2K_i-3$. In fact a constant mean on
every selected cell contributes only the alternating endpoint
imbalance at each height. The Bessel test vectors and the tilt
$\lambda_h$ in Theorem~\ref{thm:bias} encode different information.
We have not identified the conditional bias in that theorem with
the Bessel test against a single bounded observable.
Neither the two estimates separately, nor their juxtaposition,
settles the Keane half-density problem.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.


\begin{thebibliography}{99}

\bibitem{CassaigneHenry}
Julien Cassaigne and Rapha\"el Henry,
\emph{The complexity of smooth words over binary alphabets},
arXiv:2603.10733v7 (2026).
\url{https://arxiv.org/abs/2603.10733v7}.

\bibitem{DekkingStructure}
F. M. Dekking,
\emph{On the structure of self-generating sequences},
S\'eminaire de Th\'eorie des Nombres de Bordeaux (1980--1981),
expos\'e 31, 1--6.

\bibitem{DekkingLong}
F. M. Dekking,
\emph{What is the long range order in the Kolakoski sequence?},
in R. V. Moody (ed.), The Mathematics of Long-Range Aperiodic Order,
NATO ASI Series C, vol. 489, Kluwer, 1997, 115--125.

\bibitem{DellaCorte}
Alessandro Della Corte,
\emph{Kolakoski sequence: links between recurrence, symmetry and limit density},
Open Journal of Discrete Applied Mathematics \textbf{4} (2021), no. 1,
29--44.
\href{https://doi.org/10.30538/psrp-odam2021.0052}{doi:10.30538/psrp-odam2021.0052}.

\bibitem{Kolakoski}
William Kolakoski,
\emph{Self generating runs}, Problem 5304,
American Mathematical Monthly \textbf{72} (1965), 674.

\bibitem{LiuLiu}
Chunqing Liu and Chuyu Liu,
\emph{Local discrepancy and divergent interval moments in the classical Kolakoski sequence},
Hexagon 2612.05053v1 (2026).
\url{https://hexagonmath.org/2612.05053v1}.

\bibitem{LiuLiuCut}
Chunqing Liu and Chuyu Liu,
\emph{Simultaneous cut-optimal matchings on two scales of the classical Kolakoski sequence},
Hexagon 2701.00878v1 (2027).
\url{https://hexagonmath.org/2701.00878v1}.

\bibitem{Nilsson}
Johan Nilsson,
\emph{Letter frequencies in the Kolakoski sequence},
Acta Physica Polonica A \textbf{126} (2014), 549--552.
\href{https://doi.org/10.12693/APhysPolA.126.549}{doi:10.12693/APhysPolA.126.549}.

\bibitem{Oldenburger}
Rufus Oldenburger,
\emph{Exponent trajectories in symbolic dynamics},
Transactions of the American Mathematical Society \textbf{46} (1939),
453--466.

\bibitem{PaglinoAncestor}
Johnny Paglino,
\emph{An entropy lower bound for the ancestor histories of the Kolakoski sequence},
public research note, version 1.2 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/entropy/entropy-bound/NOTE.md}{Fixed online version}.

\bibitem{PaglinoInformation}
Johnny Paglino,
\emph{An information gap for the symmetric Kolakoski-type measure, and the exact rate of reverse branch entropy},
public research note, version 1.4 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/entropy/information-gap/NOTE.md}{Fixed online version}.

\bibitem{PaglinoFixed}
Johnny Paglino,
\emph{Regular biased fixed laws of the run-length derivative: a one-type criterion, and a three-edge lemma},
public research note, version 2 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/measures/biased-fixed-laws/NOTE.md}{Fixed online version}.

\bibitem{PaglinoAddress}
Johnny Paglino,
\emph{The sorted address spectrum of smooth words dilates by the mean letter},
public research note (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/measures/address-spectrum/NOTE.md}{Fixed online version}.

\bibitem{PaglinoLimit}
Johnny Paglino,
\emph{Limit laws of the Kolakoski sequence and its minimal subsystems},
public research note, version 2 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/structure/limit-laws/NOTE.md}{Fixed online version}.

\bibitem{PaglinoOneMean}
Johnny Paglino,
\emph{One mean letter in every limit law of the Kolakoski sequence, under a condition on cancellation},
public research note, version 2 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/structure/one-mean/NOTE.md}{Fixed online version}.

\bibitem{PaglinoRay}
Johnny Paglino,
\emph{Balance along one tower of the Kolakoski recursion: every ray, a generic ray, almost every ray},
public research note, version 1.1 (2026).
\href{https://github.com/paglijoh-code/kolakoski-results/blob/96ba0a19ea91f2936ece4ef71a111f88164dfd99/results/measures/one-ray/NOTE.md}{Fixed online version}.

\bibitem{Potzsche}
Christian P\"otzsche,
\emph{Continuity of the Sacker--Sell spectrum on the half line},
Dynamical Systems \textbf{33} (2018), 27--53.
\href{https://doi.org/10.1080/14689367.2017.1293613}{doi:10.1080/14689367.2017.1293613}.

\bibitem{Rao}
Micha\"el Rao,
\emph{Trucs et bidules sur la s\'equence de Kolakoski},
public research note (2012).
\url{https://www.arthy.org/kola/kola.php}.

\end{thebibliography}
\end{document}